\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{1F6555}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Swaps to alternation},pdfauthor={Jaden Wong},pdfsubject={Choosing between the two alternating binary targets}}
\newtheorem{thm}{Theorem}[section]

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Word combinatorics}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Swaps to alternation\par}
\vspace{.55em}
\noindent{\Large Choosing between the two alternating binary targets\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05A15}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
A balanced binary word can be made alternating by adjacent exchanges in either of two orientations. Under uniform sampling the signed difference of the two costs is uniform on the integers from minus the half-length to the half-length in steps of two. In each difference class we determine both extremes of the cheaper cost and their multiplicities. We give exact finite counts and conditional averages for lengths 32 through 48.
\end{abstract}
\section{Moving the ones}
Take a word with $n$ zeros and $n$ ones, the latter in positions $p_1<\cdots<p_n$. The alternating targets have ones in odd or even positions respectively. Write $A,B$ for the least numbers of exchanges of neighboring bits needed to reach these targets.

For a prescribed increasing target list $q$ the distance is $\sum_i|p_i-q_i|$. Indeed useful exchanges never change the order of the ones, and each exchange moves a single one by one position. If a one must move left and is blocked, trace its consecutive block leftwards. The leftmost member also needs to move left since target positions are strictly increasing. It has a free site in that direction. The rightward case is symmetric. Thus a reducing step exists until the lower bound is attained.

Let $z$ count indices with $p_i\ge2i$. The odd and even target costs differ by one on each coordinate, with the odd target more expensive exactly at these $z$ indices. Consequently
\[
 A-B=2z-n,\qquad
 \min(A,B)=\min(z,n-z)+\sum_i e_i,
\]
where $e_i$ is the distance from $p_i$ to the nearer of $2i-1,2i$. The first term is the extra cost imposed by choosing one orientation for the entire word.

\section{Why each difference occurs equally often}
View ones as up steps and zeros as down steps. Just before the $i$th up step the height is $2i-1-p_i$. Thus $z$ counts up steps beginning below zero. This is the classical Chung--Feller statistic \cite{ref}. We include a generating function proof to establish the normalization used here.

Let $C(x)$ count nonnegative balanced paths by semilength, including the empty path. Splitting at the first return gives $C=1+xC^2$. A balanced path is a sequence of positive and negative excursions. A positive excursion contributes $xC(x)$, since removing its outer steps leaves a nonnegative path. A negative excursion of semilength $j$ contributes $j$ to $z$. With $y$ marking this contribution the series is
\[
 \frac1{1-xC(x)-xyC(xy)}
 =\frac{C(x)-yC(xy)}{1-y}.
\]
Multiplication and the quadratic equation verify the identity. The coefficient at $x^n$ is therefore $[x^n]C(x)$ times $1+y+\cdots+y^n$. Since there are $\binom{2n}n$ words, every class has $\binom{2n}n/(n+1)$ members.

Choosing the better target saves $\max(0,2z-n)$ exchanges compared with always aiming at odd positions. Averaging over the equally likely classes gives $m(m+1)/(2m+1)$ for $n=2m$ and $(m+1)/2$ for $n=2m+1$.

\section{Extremes inside a class}
\begin{thm}
Set $u=\min(z,n-z)$. The minimum cheaper cost at fixed $z$ is $u$, attained $\binom nz$ times. The maximum is
\[
 u+\binom z2+\binom{n-z}2.
\]
It occurs twice if both signs of excursion are present and once otherwise.
\end{thm}
\begin{proof}
All $e_i$ vanish precisely when each consecutive pair of sites contains one one. Choose the $z$ pairs in which it comes second.

In a positive excursion $e_i$ is the starting height of the up step. Within an excursion of semilength $s$ the $j$th up step starts at height at most $j-1$. Equality throughout forces all up steps first. In a negative excursion $e_i$ is the absolute height just after the up step. The $j$th such height is at most $s-j$ because only that many up steps remain. Equality throughout requires all down steps first. Thus either sign contributes at most $\binom s2$ with a unique maximizer. Combining two positive lengths strictly increases the sum of these bounds by their product. Each sign with nonzero total must therefore use a single excursion, and either order of the two signs works.
\end{proof}

The program tracks the number $i$ of ones placed, the current $z$ and the odd cost. On placing a one at site $j$ it adds $|j-2i-1|$ to the cost before incrementing $i$. Appending zero leaves the three entries unchanged. Both counts of bits are capped at $n$. Every word has one construction history, so the final multiplicities give the conditional averages directly.

\lead{Verification.}
The attached \texttt{anc/check.py} regenerates the numerical tables using the Python standard library. Breadth-first search from both targets checks the full distribution through fourteen bits. Lean 4.19.0 checked the coordinate difference and minimum arithmetic twice. The main arguments and numerical tables are outside the formalization. OpenAI Codex generated the mathematics, manuscript and code under the direction of contributor Jaden Wong. No human review is claimed.

\clearpage\subsection*{32 bits}
Each row contains 35357670 words. The signed difference is odd-target cost minus even-target cost. The two counts refer to the displayed extremes of the cheaper cost.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$z$&diff.&low&high&at low&at high&mean\\\midrule
0&-16&0&120&1&1&36.2360\\
1&-14&1&106&16&2&29.7360\\
2&-12&2&94&120&2&25.7037\\
3&-10&3&84&560&2&23.0330\\
4&-8&4&76&1820&2&21.3078\\
5&-6&5&70&4368&2&20.3238\\
6&-4&6&66&8008&2&19.9683\\
7&-2&7&64&11440&2&20.1771\\
8&0&8&64&12870&2&20.9168\\
9&2&7&64&11440&2&20.1771\\
10&4&6&66&8008&2&19.9683\\
11&6&5&70&4368&2&20.3238\\
12&8&4&76&1820&2&21.3078\\
13&10&3&84&560&2&23.0330\\
14&12&2&94&120&2&25.7037\\
15&14&1&106&16&2&29.7360\\
16&16&0&120&1&1&36.2360\\
\bottomrule\end{tabular}\end{center}
\lead{Choosing the target.} The average saving over committing to the odd target is $4.23529$ swaps.
\clearpage\subsection*{34 bits}
Each row contains 129644790 words. The signed difference is odd-target cost minus even-target cost. The two counts refer to the displayed extremes of the cheaper cost.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$z$&diff.&low&high&at low&at high&mean\\\midrule
0&-17&0&136&1&1&40.2575\\
1&-15&1&121&17&2&33.2575\\
2&-13&2&108&136&2&28.8484\\
3&-11&3&97&680&2&25.8601\\
4&-9&4&88&2380&2&23.8517\\
5&-7&5&81&6188&2&22.6054\\
6&-5&6&76&12376&2&21.9994\\
7&-3&7&73&19448&2&21.9619\\
8&-1&8&72&24310&2&22.4524\\
9&1&8&72&24310&2&22.4524\\
10&3&7&73&19448&2&21.9619\\
11&5&6&76&12376&2&21.9994\\
12&7&5&81&6188&2&22.6054\\
13&9&4&88&2380&2&23.8517\\
14&11&3&97&680&2&25.8601\\
15&13&2&108&136&2&28.8484\\
16&15&1&121&17&2&33.2575\\
17&17&0&136&1&1&40.2575\\
\bottomrule\end{tabular}\end{center}
\lead{Choosing the target.} The average saving over committing to the odd target is $4.50000$ swaps.
\clearpage\subsection*{36 bits}
Each row contains 477638700 words. The signed difference is odd-target cost minus even-target cost. The two counts refer to the displayed extremes of the cheaper cost.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$z$&diff.&low&high&at low&at high&mean\\\midrule
0&-18&0&153&1&1&44.4367\\
1&-16&1&137&18&2&36.9367\\
2&-14&2&123&153&2&32.1510\\
3&-12&3&111&816&2&28.8458\\
4&-10&4&101&3060&2&26.5554\\
5&-8&5&93&8568&2&25.0490\\
6&-6&6&87&18564&2&24.1958\\
7&-4&7&83&31824&2&23.9175\\
8&-2&8&81&43758&2&24.1672\\
9&0&9&81&48620&2&24.9198\\
10&2&8&81&43758&2&24.1672\\
11&4&7&83&31824&2&23.9175\\
12&6&6&87&18564&2&24.1958\\
13&8&5&93&8568&2&25.0490\\
14&10&4&101&3060&2&26.5554\\
15&12&3&111&816&2&28.8458\\
16&14&2&123&153&2&32.1510\\
17&16&1&137&18&2&36.9367\\
18&18&0&153&1&1&44.4367\\
\bottomrule\end{tabular}\end{center}
\lead{Choosing the target.} The average saving over committing to the odd target is $4.73684$ swaps.
\clearpage\subsection*{38 bits}
Each row contains 1767263190 words. The signed difference is odd-target cost minus even-target cost. The two counts refer to the displayed extremes of the cheaper cost.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$z$&diff.&low&high&at low&at high&mean\\\midrule
0&-19&0&171&1&1&48.7694\\
1&-17&1&154&19&2&40.7694\\
2&-15&2&139&171&2&35.6072\\
3&-13&3&126&969&2&31.9856\\
4&-11&4&115&3876&2&29.4143\\
5&-9&5&106&11628&2&27.6495\\
6&-7&6&99&27132&2&26.5520\\
7&-5&7&94&50388&2&26.0372\\
8&-3&8&91&75582&2&26.0526\\
9&-1&9&90&92378&2&26.5674\\
10&1&9&90&92378&2&26.5674\\
11&3&8&91&75582&2&26.0526\\
12&5&7&94&50388&2&26.0372\\
13&7&6&99&27132&2&26.5520\\
14&9&5&106&11628&2&27.6495\\
15&11&4&115&3876&2&29.4143\\
16&13&3&126&969&2&31.9856\\
17&15&2&139&171&2&35.6072\\
18&17&1&154&19&2&40.7694\\
19&19&0&171&1&1&48.7694\\
\bottomrule\end{tabular}\end{center}
\lead{Choosing the target.} The average saving over committing to the odd target is $5.00000$ swaps.
\clearpage\subsection*{40 bits}
Each row contains 6564120420 words. The signed difference is odd-target cost minus even-target cost. The two counts refer to the displayed extremes of the cheaper cost.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$z$&diff.&low&high&at low&at high&mean\\\midrule
0&-20&0&190&1&1&53.2516\\
1&-18&1&172&20&2&44.7516\\
2&-16&2&156&190&2&39.2132\\
3&-14&3&142&1140&2&35.2755\\
4&-12&4&130&4845&2&32.4242\\
5&-10&5&120&15504&2&30.4024\\
6&-8&6&112&38760&2&29.0629\\
7&-6&7&106&77520&2&28.3150\\
8&-4&8&102&125970&2&28.1012\\
9&-2&9&100&167960&2&28.3858\\
10&0&10&100&184756&2&29.1495\\
11&2&9&100&167960&2&28.3858\\
12&4&8&102&125970&2&28.1012\\
13&6&7&106&77520&2&28.3150\\
14&8&6&112&38760&2&29.0629\\
15&10&5&120&15504&2&30.4024\\
16&12&4&130&4845&2&32.4242\\
17&14&3&142&1140&2&35.2755\\
18&16&2&156&190&2&39.2132\\
19&18&1&172&20&2&44.7516\\
20&20&0&190&1&1&53.2516\\
\bottomrule\end{tabular}\end{center}
\lead{Choosing the target.} The average saving over committing to the odd target is $5.23810$ swaps.
\clearpage\subsection*{42 bits}
Each row contains 24466267020 words. The signed difference is odd-target cost minus even-target cost. The two counts refer to the displayed extremes of the cheaper cost.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$z$&diff.&low&high&at low&at high&mean\\\midrule
0&-21&0&210&1&1&57.8798\\
1&-19&1&191&21&2&48.8798\\
2&-17&2&174&210&2&42.9652\\
3&-15&3&159&1330&2&38.7119\\
4&-13&4&146&5985&2&35.5811\\
5&-11&5&135&20349&2&33.3035\\
6&-9&6&126&54264&2&31.7239\\
7&-7&7&119&116280&2&30.7458\\
8&-5&8&114&203490&2&30.3070\\
9&-3&9&111&293930&2&30.3675\\
10&-1&10&110&352716&2&30.9034\\
11&1&10&110&352716&2&30.9034\\
12&3&9&111&293930&2&30.3675\\
13&5&8&114&203490&2&30.3070\\
14&7&7&119&116280&2&30.7458\\
15&9&6&126&54264&2&31.7239\\
16&11&5&135&20349&2&33.3035\\
17&13&4&146&5985&2&35.5811\\
18&15&3&159&1330&2&38.7119\\
19&17&2&174&210&2&42.9652\\
20&19&1&191&21&2&48.8798\\
21&21&0&210&1&1&57.8798\\
\bottomrule\end{tabular}\end{center}
\lead{Choosing the target.} The average saving over committing to the odd target is $5.50000$ swaps.
\clearpage\subsection*{44 bits}
Each row contains 91482563640 words. The signed difference is odd-target cost minus even-target cost. The two counts refer to the displayed extremes of the cheaper cost.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$z$&diff.&low&high&at low&at high&mean\\\midrule
0&-22&0&231&1&1&62.6505\\
1&-20&1&211&22&2&53.1505\\
2&-18&2&193&231&2&46.8598\\
3&-16&3&177&1540&2&42.2912\\
4&-14&4&163&7315&2&38.8816\\
5&-12&5&151&26334&2&36.3492\\
6&-10&6&141&74613&2&34.5310\\
7&-8&7&133&170544&2&33.3251\\
8&-6&8&127&319770&2&32.6647\\
9&-4&9&123&497420&2&32.5060\\
10&-2&10&121&646646&2&32.8210\\
11&0&11&121&705432&2&33.5944\\
12&2&10&121&646646&2&32.8210\\
13&4&9&123&497420&2&32.5060\\
14&6&8&127&319770&2&32.6647\\
15&8&7&133&170544&2&33.3251\\
16&10&6&141&74613&2&34.5310\\
17&12&5&151&26334&2&36.3492\\
18&14&4&163&7315&2&38.8816\\
19&16&3&177&1540&2&42.2912\\
20&18&2&193&231&2&46.8598\\
21&20&1&211&22&2&53.1505\\
22&22&0&231&1&1&62.6505\\
\bottomrule\end{tabular}\end{center}
\lead{Choosing the target.} The average saving over committing to the odd target is $5.73913$ swaps.
\clearpage\subsection*{46 bits}
Each row contains 343059613650 words. The signed difference is odd-target cost minus even-target cost. The two counts refer to the displayed extremes of the cheaper cost.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$z$&diff.&low&high&at low&at high&mean\\\midrule
0&-23&0&253&1&1&67.5605\\
1&-21&1&232&23&2&57.5605\\
2&-19&2&213&253&2&50.8939\\
3&-17&3&196&1771&2&46.0101\\
4&-15&4&181&8855&2&42.3223\\
5&-13&5&168&33649&2&39.5360\\
6&-11&6&157&100947&2&37.4806\\
7&-9&7&148&245157&2&36.0487\\
8&-7&8&141&490314&2&35.1696\\
9&-5&9&136&817190&2&34.7956\\
10&-3&10&133&1144066&2&34.8954\\
11&-1&11&132&1352078&2&35.4498\\
12&1&11&132&1352078&2&35.4498\\
13&3&10&133&1144066&2&34.8954\\
14&5&9&136&817190&2&34.7956\\
15&7&8&141&490314&2&35.1696\\
16&9&7&148&245157&2&36.0487\\
17&11&6&157&100947&2&37.4806\\
18&13&5&168&33649&2&39.5360\\
19&15&4&181&8855&2&42.3223\\
20&17&3&196&1771&2&46.0101\\
21&19&2&213&253&2&50.8939\\
22&21&1&232&23&2&57.5605\\
23&23&0&253&1&1&67.5605\\
\bottomrule\end{tabular}\end{center}
\lead{Choosing the target.} The average saving over committing to the odd target is $6.00000$ swaps.
\clearpage\subsection*{48 bits}
Each row contains 1289904147324 words. The signed difference is odd-target cost minus even-target cost. The two counts refer to the displayed extremes of the cheaper cost.
\begin{center}\renewcommand{\arraystretch}{0.98}\small\setlength{\tabcolsep}{5pt}\begin{tabular}{rrrrrrr}\toprule
$z$&diff.&low&high&at low&at high&mean\\\midrule
0&-24&0&276&1&1&72.6069\\
1&-22&1&254&24&2&62.1069\\
2&-20&2&234&276&2&55.0644\\
3&-18&3&216&2024&2&49.8658\\
4&-16&4&200&10626&2&45.9001\\
5&-14&5&186&42504&2&42.8606\\
6&-12&6&174&134596&2&40.5691\\
7&-10&7&164&346104&2&38.9131\\
8&-8&8&156&735471&2&37.8176\\
9&-6&9&150&1307504&2&37.2316\\
10&-4&10&146&1961256&2&37.1207\\
11&-2&11&144&2496144&2&37.4625\\
12&0&12&144&2704156&2&38.2445\\
13&2&11&144&2496144&2&37.4625\\
14&4&10&146&1961256&2&37.1207\\
15&6&9&150&1307504&2&37.2316\\
16&8&8&156&735471&2&37.8176\\
17&10&7&164&346104&2&38.9131\\
18&12&6&174&134596&2&40.5691\\
19&14&5&186&42504&2&42.8606\\
20&16&4&200&10626&2&45.9001\\
21&18&3&216&2024&2&49.8658\\
22&20&2&234&276&2&55.0644\\
23&22&1&254&24&2&62.1069\\
24&24&0&276&1&1&72.6069\\
\bottomrule\end{tabular}\end{center}
\lead{Choosing the target.} The average saving over committing to the odd target is $6.24000$ swaps.

\end{document}